\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Finite Probes for Quadratic Translations: A Sharp Simultaneous Threshold and Weak-Limit Rigidity},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\sm}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\title[Finite Probes for Quadratic Translations]{Finite Probes for Quadratic Translations: A Sharp Simultaneous Threshold and Weak-Limit Rigidity}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}
\subjclass[2020]{37A17, 11J13, 15A63, 22E40}
\keywords{Quadratic translations, dense subgroups, homogeneous dynamics, weak limits, rank-one matrices, Eisenstein criterion}

\begin{document}

\begin{abstract}
Let $E=\R^{m\times n}$, $E'=\R^{n\times m}$, and $q=mn$. We prove a sharp simultaneous threshold for quadratic translation generation: for independent random matrices $t_1,\dots,t_k\in E$ whose laws charge no zero set of any nonzero polynomial of degree at most two, the additive subgroup $\sum_{i=1}^k \Z\,t_i w t_i$ is dense in $E$ simultaneously for all $w\in E'\setminus\{0\}$ almost surely when $k\ge 2q$, and fails almost surely when $k<2q$. We also construct an explicit deterministic tuple of $2q$ rank-one matrices achieving this simultaneous density via Lagrange interpolation and Eisenstein's criterion at~$2$. In Section~5, we apply this fixed-marginal threshold to the relative rigidity framework of~\cite{PerClocks}, anchoring at the original future and drawing $2q$ independent fresh futures before taking the weak limit so that dense projective translation invariance persists without passing conditional kernels through the weak limit.
\end{abstract}

\maketitle

\section{The simultaneous test}
Let $E=\R^{m\times n}$, $E'=\R^{n\times m}$, $m,n\ge1$ and
$q=mn$. A probability on $E$ is called admissible here if it
charges no zero set of any nonzero real polynomial of degree
at most two. Translates are admissible as well.
For $T=(t_1,\ldots,t_k)\in E^k$ consider the property
\begin{equation}\label{test}
\forall w\in E'\setminus\{0\},\qquad
\overline{\sum_{i=1}^k\Z\, t_i w t_i}=E .
\end{equation}
\begin{theorem}\label{sharp}
For independent $t_i$ with admissible laws, \eqref{test} holds
almost surely for $k\ge2q$ and fails almost surely for $k<2q$.
There are explicit deterministic tuples of $2q$ rank-one
matrices satisfying \eqref{test}.
\end{theorem}
The lower bound concerns simultaneous testing. It does not
assert that the original rigidity problem needs this many
samples, or that a preassigned $w$ is as hard to test.

\section{Upper bound}
A subgroup of Euclidean space fails to be dense precisely
when a nonzero real linear functional takes integer values on it.
Indeed a proper closed subgroup is a vector subspace plus
a discrete lattice in a complementary subspace. Take a nonzero
dual lattice element or a functional vanishing on its span.

For $\ell\in E^*\setminus\{0\}$ and $w\ne0$ write
\[
           H_{w,\ell}(t)=\ell(twt).
\]
This homogeneous quadratic is nonzero. On $t=ab^\top$ it equals
$(b^\top w a)\ell(ab^\top)$, a product of two nonzero polynomials
in $a,b$. Hence it cannot be constant. The change
$(w,\ell)\mapsto(cw,c^{-1}\ell)$ preserves $H$. Cover all possible
forms by normalizing any one nonzero entry of $w$ to one.
Each resulting parameter space is open in $\R^{2q-1}$.

\begin{lemma}\label{chart}
Let $D$ be open in $\R^d$ and let $\theta\mapsto H_\theta$
be an analytic family of nonconstant polynomials of degree at
most two on $E$ (the coefficients are real analytic).
For independent admissible samples and any fixed
$z_1,\ldots,z_{d+1}\in\R$, almost surely no $\theta\in D$
satisfies
\[
           H_\theta(t_i)=z_i\quad (1\le i\le d+1).
\]
\end{lemma}
\begin{proof}
The bad event is Borel. Exhaust $D$ by compact sets and project
the relatively closed incidence set over each compact parameter
set. The projections are closed. For $d=0$ the assertion follows
from admissibility. In higher dimensions treat the countably
many connected components separately. On each choose one
parameter. Almost surely the first equation fails at each of
these chosen points. For such a first sample the analytic function
$f(\theta)=H_\theta(t_1)-z_1$ is not identically zero on any
component.

At any zero of $f$ some derivative of finite order is nonzero
by analyticity. Take one of least such order and remove one
differentiation. The resulting derivative vanishes there with
nonzero gradient. The regular zero sets of all these derivatives
are covered by countably many analytic charts of dimension
$d-1$ by the implicit function theorem and second countability.
The charts may cover extra points, which is harmless.

Restrict the family to each chart and apply induction to the
remaining $d$ samples. Thus for each such first sample the
section of the bad event has probability zero. Fubini gives the
claim with no measurable choice of charts.
\end{proof}
Apply Lemma~\ref{chart} with $d=2q-1$ and take the countable
union over integer target vectors and the finitely many
normalizations. This proves sufficiency in Theorem~\ref{sharp}.

\section{The lower bound}
Index the entries of $t$ by $h=in+j$, $0\le i<m$, $0\le j<n$.
Write $\ell(t)=\sum_h L_h t_{ij}$ and $W_h=w_{ji}$, with
$h=in+j$ in each summand. Consider the rank-one curve
\[
       T(s)_{ij}=s^{in+j},\quad
       H_{w,\ell}(T(s))=W(s)L(s),\qquad
       W(s)=\sum_h W_hs^h,\quad L(s)=\sum_h L_hs^h .
\]
Indeed $T(s)$ is the outer product of $(s^{in})_i$ and $(s^j)_j$.
Normalize $W_0=1$, and take the parameter point
$W(s)=1$, $L(s)=s^{q-1}$. On this curve the derivative polynomials
in the parameters $L_0,\dots,L_{q-1},W_1,\dots,W_{q-1}$
are exactly
\[
            1,s,\ldots,s^{q-1},s^q,\ldots,s^{2q-2}.
\]
Thus the $2q-1$ derivatives are linearly independent homogeneous
quadratics on $E$, also for $q=1$.

For $1\le k\le2q-1$ the evaluation matrix of these derivatives
on $t_1,\ldots,t_k$ has row rank $k$ almost surely. Given
earlier independent rows, a nonzero vector annihilating them
corresponds to a nonzero quadratic. The next sample avoids its
zero set almost surely. This reasoning can be applied section
by section since rank is Borel.

The map from the normalized parameters to
$(H_{w,\ell}(t_i))_{1\le i\le k}$ is therefore a submersion
at the chosen parameter point. Its image contains an open set,
hence a nonzero rational vector. Rescale $\ell$ by a common
denominator. All the evaluations are now integral, which
precludes \eqref{test}. The empty tuple fails trivially.

\section{An explicit tuple}
Use the same rank-one curve and set
\[
 t_i=i T(i)\quad(1\le i\le 2q-1),\qquad
 t_{2q}=\beta T(\beta),\qquad \beta=2^{1/(2q+1)} .
\]
For nonzero $w,\ell$ the evaluations come from the nonzero
polynomial $P(s)=s^2W(s)L(s)$, of degree at most $2q$.
If its first $2q-1$ values are integers, interpolation of
$P(s)/s^2$ at the distinct nonzero integer nodes gives rational
coefficients. The last evaluation cannot be integral. Otherwise
$P(s)-P(\beta)$ is a nonzero rational polynomial of degree
at most $2q$ vanishing at a number of degree $2q+1$ by
Eisenstein at two. This proves the deterministic assertion.
For the first $2q-1$ nodes alone, $W=L=1$ already gives
integer values. A rational tuple alone can never certify
\eqref{test}, since a rational $w\ne0$ then gives generators
in a common scaled integer lattice.
\hfill$\square$

\section{Application to the limiting translation}
Here we use the hypotheses and constructions of Sections 2--7
of~\cite{PerClocks}, in the branch with a nontrivial pair. We need
only the pair before resampling, the kernel identity and the
leaf classes. We spell out the dependence since the two lattice
points may be singularly coupled.

Write $u(x)$ for a lower shear and $v(w)$ for an upper shear.
The stationary law $P$ of the source, auxiliary state and lattice
is invariant under the step $F$ of~\cite{PerClocks}. Its leaf class
$\sigma$ is a Radon measure up to positive scale on $E$ with
zero in its support. Three facts from~\cite[Section~6]{PerClocks} are used.
\begin{itemize}
\item On a common conull set, two points on one lower-shear
orbit over the same base have classes related by translation
of the origin. This is simultaneous for all good pairs.
\item Iterating the step with accumulated time $S$ and block
rotation $k$ pushes the class by $e^S O_k$, where $O_k$ is
the induced orthogonal action on $E$.
\item At the point $u(x)z$ the centered class is a function
of the past $p$, the auxiliary state $y$ and $z$ alone.
\end{itemize}
To check the first fact, lift $P$ by counting all representatives
in the real matrix group. Weight by a strictly positive continuous
integrable function, disintegrate over the base and the orbit
$UG$ of a lift $G$ under left multiplication by the lower
shear group, then divide out the weight. The resulting fiber
measures are unique up to scale. Right lattice corrections and
iterates give equivariance by uniqueness on a common conull set.
A null set of lifts misses \emph{every} lift of almost every lattice
by the counting construction. Thus two good endpoints can use
representatives $G,u(t)G$ and the very same fiber measure. For
the third fact, disintegrate the lift of $(p,y,z)$ first. Adjoining
the future with its past kernel and applying $u(x)$ preserves
the orbit and centered coordinates by commutativity. This
recovers the original counting lift.

\subsection*{Use the original future as the anchor}
Choose $l$ uniform on $\{1,\ldots,N\}$. With the common past,
the original future value $x_0$, the bounded displacement $w$
and $r=\exp(-\sum_{j=-l+1}^0s_{\omega_j})$, the pair in~\cite[Section~7]{PerClocks} has
\[
        z'=u(-x_0)v(rw)u(x_0)z .
\]
For every fixed $l$ the original points have marginals $P$,
and $\|w\|\ge\delta$ with probability at least a constant
$c>0$ independent of $l$, for some $\delta>0$.
Retain that pair. Draw $2q$ new futures independently from the
past kernel, conditionally independent of all original data
given $p$. Their values are $x_1,\ldots,x_{2q}$. For each
$i=0,\ldots,2q$ use the pair $u(x_i)z,u(x_i)z'$ with its own
source and the common $y$. Both marginals are $P$ for fixed
$l$, by the kernel identity for the fresh draws and by construction
for the original draw.

The joint law of $(x_0,\ldots,x_{2q})$ is the same at every $N$,
namely the mixture of $\kappa_p^{\otimes(2q+1)}$ over the past.
Here $\kappa_p$ is the law of $x$ given $p$. Conditional on $p,x_0$
the differences $t_i=x_i-x_0$ for $i>0$ are independent with
admissible laws. Thus \eqref{test} holds almost surely. This
Borel property persists in every joint weak limit retaining
the tuple, simply because its marginal distribution is fixed.
No independence from the other limiting coordinates is required.

For each future separately, use its first time $j_i$ with
$S_{j_i}\ge-\log r$ and set $B_i=r e^{S_{j_i}}O_{k_i}$ with
$k_i$ the accumulated rotation. These similarities and their
inverses lie in compact sets. For a fixed full source any given
step is selected by at most $1+\lceil s_+/s_-\rceil$ choices
of $l$, since the matching interval has length at most $s_+$
and successive targets are at least $s_-$ apart.

\subsection*{Taking one joint limit}
Each endpoint with its class is dominated in law by a constant
times the stationary graph law. Indeed for any nonnegative test
average the fixed-$l$ marginal over $l$, group the terms
by the selected step and use the multiplicity bound. There are
at most $\lceil Ns_+/s_-\rceil+1$ possible steps, and $P$ is
stationary. This domination gives tightness. It passes to weak
limits by continuous tests, so each limiting endpoint is
on its good graph, even though the graph need only be Borel.

Normalize classes by a continuous compact bump positive near
zero. Similarity action followed by normalization is continuous
on these classes since the support contains zero. Pulling back
the two endpoint classes by $B_i$ gives the same two classes
$M_N,M_N'$ for every $i$, since this just dilates the initial
classes by $1/r$. Retain all endpoints, classes, $B_i$, the
tuple, $w$ and $r$ in one weak limit. The equalities between
pullbacks persist by continuity. Write $M,M'$ for their limits.
We have $r\to0$ in probability and $\Pr(\|w\|\ge\delta)\ge c$
in the limit. No action by an infinite dilation is needed.

Before propagation the relative matrix equals
\[
 u(t_i)v(rw)u(-t_i)=
 \sm{I-rwt_i}{rw}{-rt_iwt_i}{I+rt_iw}.
\]
After propagation the upper block is $O(r^2)$, the diagonal
errors are $O(r)$ and the lower block is $-B_i(t_iwt_i)$.
Thus by continuity the limiting endpoints differ by exactly
this lower shear. Recentering and pulling back give projectively
$M'=(\tau_{t_iwt_i})_*M$ simultaneously, where $\tau_b(t)=t+b$.
At $i=0$ the translation is zero, so $M'=M$. On $w\ne0$,
Theorem~\ref{sharp} therefore gives relative invariance under
a dense subgroup, hence all translations by continuity.
This recovers the input to~\cite[Section~9]{PerClocks}. It proves no assertion
about exceptional individual orbits.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.


\begin{thebibliography}{1}
\bibitem{PerClocks} T. Peronvuo, \emph{Multiple Equidistribution at Variable Rates for Stationary Similarities and Single Toral Rays}, Preprint, 28 December 2026, Sections~2--9.
\end{thebibliography}
\end{document}